\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{182E45}
\definecolor{outer}{HTML}{006B67}
\definecolor{inner}{HTML}{6B449A}
\definecolor{redaxis}{HTML}{B63817}
\usepackage[final,expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Annulus twists of one presentation of 8\_20},
  pdfauthor={Fereydoun Memarzanjany},
  pdfcreator={},
  pdfproducer={}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\w}[1]{\text{\ttfamily #1}}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\rev}{\mathrm{rev}}
\DeclareMathOperator{\lk}{lk}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Int}{int}
\DeclareMathOperator{\norm}{norm}

\title[Annulus twists of one presentation of $8_{20}$]{Annulus twists of one presentation of $8_{20}$}
\author{Fereydoun Memarzanjany}
\date{January 2, 2027}
\subjclass[2020]{Primary 57K10; Secondary 57K30, 57K31, 57N70, 20F05}
\keywords{annulus twist, annulus presentation, ribbon knot, slice--ribbon problem, knot peripheral system, Wirtinger presentation, Dehn surgery}
\begin{document}

\begin{abstract}
We study the oriented knots $K_n$ in $S^3$ obtained by $n$-fold annulus
twisting from one presentation of $8_{20}$ used by Abe and Tange.
Its auxiliary circle has framing $-1$ on the right arm of a planar
annulus. A band with a right-handed half-twist passes once through
the left arm. Abe and Tange proved smooth sliceness for all integers
$n$ and ribbonness for $n\ge 0$. We prove
$K_n\simeq (K_{-1-n})^{\mathrm{rev}}$ for every integer $n$, where
only the knot orientation is reversed. Thus every $K_n$ is ribbon.
An explicit automorphism of the three-component exterior group
exchanges the two filling slopes and simultaneously inverts the
knot meridian and longitude up to conjugation. Counting maps of
zero-surgery groups onto $S_4$ that take the meridian to a four-cycle
distinguishes $K_2$ from $K_{-2}$ even up to mirror image.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

An annulus twist can change a knot without changing its zero surgery. For one ribbon knot, an explicit handle argument gives ribbon disks on one side of the twist parameter. We identify which knots occur on the other side. The distinction between the sign of the twist and the orientation of the knot is essential here.

We use Osoinach's construction~\cite{Oso06} in the convention of Abe and Tange~\cite[Section~2, Lemma~2.1 and Remark~2.2]{AT16}. Throughout, page locators for papers with an arXiv version in the bibliography refer to that version. In the band presentation of Abe, Jong, Omae, and Takeuchi~\cite[Section~2, Example~2.1 and Theorem~2.8]{AJOT13}, take a planar annulus $A$ and an auxiliary unknot $c$ encircling one arm as in~\cite[Figure~2, p.~4]{AT16}. Use framing $-1$ on $c$. Attach an embedded band $b$ disjoint from $c$ by its ends on the two components of $\partial A$. The band meets $\partial A$ only at its ends and meets the interior of $A$ only in ribbon singularities. Assume that the surface is orientable. Blowing down $c$ takes the band sum of $\partial A$ to the base knot $K_0$. To obtain $K_n$, first twist along a slightly shrunken annulus $A'$ bounded by the inner circle $I$ and outer circle $O$. In the planar framing, use surgery coefficients $1/n$ on $I$ and $-1/n$ on $O$, then blow down $c$. At $n=0$ both annular fillings are meridional, denoted by $\infty$. All these knots have the same zero surgery~\cite[Lemma~2.3, p.~5]{AT16}.

If $K_0$ is ribbon, Abe and Tange prove that all these knots are smoothly slice in the standard four-ball~\cite[Theorem~3.1, p.~8]{AT16}. For the specific presentation of $8_{20}$ in the right-hand panel of their Figure~2, they prove ribbonness for $n\ge 0$~\cite[Theorem~5.4, p.~19]{AT16}. Their abstract refers to Omae's knots only as they report them. The range matters here, since their notation on p.~3 allows every integer while Theorem~5.4 specifies the nonnegative ones. Their earlier note~\cite[Corollary~1.2 and Figure~11, pp.~35, 41]{AT12} identifies the unit example in its convention as Omae's knot and gives a ribbon presentation. That identification is taken from Abe and Tange. We have not inspected Yuka Omae's 2011 Osaka master's thesis.

Our argument uses the marked peripheral curves of a link exterior to reflect the index about $-1/2$. It uses no numerical recognition of the exterior. We first specify which orientations the reflection preserves.

\begin{definition}[Orientations, peripheral systems, and ribbonness]\label{def:conventions}
Fix the standard right-handed orientation on $S^3 = \R^3\cup\{\infty\}$ and on $B^4$ with $\partial B^4 = S^3$.
\begin{enumerate}
  \item An \emph{oriented knot} $K\subset S^3$ is a smooth oriented one-dimensional submanifold diffeomorphic to $S^1$. Two oriented knots $K,K'\subset S^3$ are \emph{ambiently isotopic}, written $K\simeq K'$, if a smooth ambient isotopy of $S^3$ starting at the identity has endpoint carrying $K$ onto $K'$ with matching knot orientations. In the reversion convention of Eisermann~\cite[Definition~2.4, p.~6]{Ei07}, $K^{\rev}$ denotes the same subset $K\subset S^3$ with the opposite knot orientation and the ambient orientation of $S^3$ unchanged.
  \item Let $\nu(K)\cong S^1\times D^2$ be a closed tubular neighborhood of an oriented knot $K\subset S^3$, and let $E(K)=S^3\setminus\Int\nu(K)$ be its compact exterior. Fixing a basepoint $*\in\partial E(K)$, the \emph{oriented peripheral group system} of $K$~\cite[Section~2.1, p.~5]{Ei07} is the triple $(\pi_1(E(K),*), \mu_K, \lambda_K)$, where $\mu_K$ is the boundary of a meridional disk of $\nu(K)$ oriented so that $\lk_{S^3}(K,\mu_K)=+1$, and $\lambda_K$ is the unique oriented slope on $\partial E(K)$ homologous to $K$ in $\nu(K)$ and satisfying $\lk_{S^3}(K,\lambda_K)=0$.
  \item A knot is \emph{ribbon} if it bounds a smoothly immersed disk in $S^3$ with only transverse ribbon singularities. Each double arc has one preimage arc properly embedded in the disk and one in its interior. This definition makes invariance under ambient isotopy and reversal immediate.
\end{enumerate}
\end{definition}

Let $L = R\cup c\cup O\cup I \subset S^3$ be the four-component oriented surgery link defined by the explicit piecewise-linear grid diagram of Figure~\ref{fig:surgery-link} and the 23-crossing planar diagram table in Table~\ref{tab:pd-code}. As verified in Section~\ref{sec:diagram} (Lemma~\ref{lem:surgery-model}), $L$ represents the right-hand panel of~\cite[Figure~2, p.~4]{AT16} together with the shrunken annulus boundary $O\cup I$ of~\cite[Figure~3, p.~4, and Figure~5, p.~6]{AT16}, and Dehn filling $E(L)$ along the pre-blow-down slopes $c\colon(-1,1)$, $O\colon(1,-n)$, and $I\colon(1,n)$ produces the exterior $E(K_n)$ of Abe and Tange's $n$-fold annulus twist $K_n$ in positively oriented $S^3$, with knot orientation inherited from $R$.

\begin{theorem}[All-index reflection]\label{thm:reflection}
Let $\{K_n\}_{n\in\Z}$ be the family of oriented knots in positively oriented $S^3$ obtained by $n$-fold annulus twisting from the Abe--Tange Figure~2 presentation of $8_{20}$, oriented as on component $R$ of Figure~\ref{fig:surgery-link} (Lemma~\ref{lem:surgery-model}). For every integer $n\in\Z$, there is an ambient isotopy of oriented knots in $S^3$,
\begin{equation}\label{eq:reflection}
  K_n \;\simeq\; (K_{-1-n})^{\rev}.
\end{equation}
\end{theorem}

Reversing the chosen orientation on $R$ replaces every $K_n$ by $K_n^{\rev}$ and leaves~\eqref{eq:reflection} unchanged; forgetting knot orientation gives $K_n\simeq K_{-1-n}$ as unoriented knots in positively oriented $S^3$. In particular, the index pairs $\{0,-1\}$, $\{1,-2\}$, $\{2,-3\}$, and generally $\{n,-1-n\}$ realize the same unoriented knot types in $S^3$.

\begin{corollary}[All-integer ribbonness]\label{cor:all-ribbon}
For every integer $n\in\Z$, the knot $K_n$ is ribbon in $S^3$.
\end{corollary}

The reflection does not in general pair $n$ with $-n$. We detect the difference using the meridian in the group of the zero surgery $M_{K_n}(0)$. The underlying closed manifold is independent of $n$ by~\cite[Lemma~2.3, p.~5]{AT16}.

\begin{proposition}[Period-three $S_4$ zero-surgery count]\label{prop:s4-invariant}
For each integer $n\in\Z$, let $N(n)$ be the number of surjective group homomorphisms $\rho\colon \pi_1(M_{K_n}(0))\twoheadrightarrow S_4$ mapping the meridian of $K_n$ to a four-cycle in $S_4$ (counted as actual homomorphisms without identifying $S_4$-conjugates). Then $N(n)$ is an invariant of the unoriented knot type of $K_n$ up to mirror image, and for every $n\in\Z$,
\begin{equation}\label{eq:s4-counts}
  N(n) \;=\;
  \begin{cases}
    0  & \text{if } n\equiv 1\pmod 3,\\
    48 & \text{if } n\equiv 0\text{ or } 2\pmod 3.
  \end{cases}
\end{equation}
In particular, $K_2$ and $K_{-2}$ are not ambiently isotopic in $S^3$, even as unoriented knots up to mirror image, and likewise $K_1$ is distinct from $K_0 = 8_{20}$.
\end{proposition}

\begin{remark}[Scope, related literature, and open questions]\label{rem:scope}
We record the dependence on the presentation and distinguish several related results.
\begin{enumerate}
  \item \emph{Choice of band.} A single knot can admit different band presentations~\cite[Example~2.1, Figure~4, pp.~4--5]{AJOT13}. Our band is the lower-left presentation there with $m=1$. The proof of~\cite[Corollary~2.10, pp.~9--11]{AJOT13} treats large indices for odd $m$ and induced framing zero. Our reflection concerns all integers for this one band. Corollary~\ref{cor:all-ribbon} uses the nonnegative case of~\cite[Theorem~5.4]{AT16}. We infer no uniform fusion number from the bundle labelled $4n+4$ in~\cite[Figure~27, p.~24]{AT16} and make no claim about the general belt-sphere conjecture~\cite[Conjecture~6.1]{AT16} or the Slice--Ribbon Conjecture.
  \item \emph{Comparison with Abe--Tagami on $6_3$.} Abe and Tagami~\cite[Example~5.5, Figure~4, and Remark~5.10, pp.~9--12]{ATag16} study an annulus presentation of $6_3$, whose diagram is obtained by switching crossing~$10$ of Figure~\ref{fig:surgery-link}, blowing down $c$ and omitting the axes (see Lemma~\ref{lem:affine-control}). Using a fiber-compatible monodromy factorization and Oba's plane-field invariant $d_3(\xi_n)=-n^2-n+3/2$, they note that their $6_3$ twists coincide if and only if $n=m$ or $n+m=-1$. Our proof for $8_{20}$ uses neither fiber compatibility nor contact invariants nor hyperbolicity, and makes no converse classification claim beyond the mod-$3$ separation of Proposition~\ref{prop:s4-invariant}.
  \item \emph{Other descriptions of $8_{20}$.} Park~\cite[Figures~16--20 and Proposition~5.2, pp.~15--17]{Pa18} proves smooth sliceness for every integer. In his Figure~17 the outer coefficient is $1+1/n$ and the inner one is $1-1/n$ after blow-down. Matching outer with outer thus reverses the index relative to~\eqref{eq:post-blowdown-slopes}. Manolescu and Piccirillo~\cite[Section~6.2 and Figures~18--19, pp.~22--25]{MP23} include $J_1[1]=8_{20}$ and draw ribbon moves for both unit twists at $m=k=1$, where $m=3-2k$. Those drawings cover the two unit cases.
  \item \emph{Related results.} Theorem~\ref{thm:reflection} does not identify a particular zero-surgery map or the image of the old meridian under such a map, even at $n=-1$. Compare~\cite[Figure~5]{AT16} and~\cite[Definition~6.1 and Question~6.6, pp.~10, 13]{ATag21}. The inequivalent disks of~\cite[Theorem~1.1, p.~1]{AT22} start from $4_1\#4_1$ and have diffeomorphic exteriors. Takioka's classification~\cite[abstract]{Ta19} concerns that disk sequence. The flat annuli of~\cite[Section~9.3, Figure~4, p.~417]{AKW26} have unlinked axes. Here the axes link once after blow-down. The trace parameter of~\cite[Theorems~1.2 and~1.6, pp.~1--2, and proof on p.~8]{KM26} is a nonzero framing. Our twist index instead varies the knot at fixed zero framing. Yuka Omae's 2011 Osaka master's thesis is named only as reference Om on p.~26 of~\cite{AT16}. We have not inspected it. Every statement here that depends on that thesis, including the unit example in~\cite{AT12}, is cited indirectly through Abe and Tange. We make no priority claim for the reflection.
\end{enumerate}
\end{remark}

\section{Methodology}\label{sec:methodology}

Fereydoun Memarzanjany directed the project and selected the research questions and editorial requirements. The proofs and exposition were developed with substantial AI assistance.

\subsection*{Research and review}
Anthropic Claude Opus~5.5 observed the candidate index reflection computationally using a 19-tetrahedron retriangulation in \code{SnapPy}~3.3.2. Earlier Google Gemini~4 Neon work supplied finite-quotient leads and a test diagram under a different index convention. These exploratory identifications are unnecessary for the proof. SnapPy was used only for that exploration. The finite checks in Section~\ref{sec:verification} are exact Python~3.12.3 calculations from the printed coordinates, words and enumeration rules, and they do not use SnapPy. The written argument does not determine any contribution from Spherogram~2.4.1.

Figure~\ref{fig:surgery-link} is an original TikZ coordinate diagram. It illustrates the configuration in the right panel of Abe and Tange's Figure~2~\cite[p.~4]{AT16}: the band on the left carries a right-handed half-twist, and the auxiliary circle on the right has framing $-1$. The circles $O$ and $I$ follow the configuration of their Figures~3 and~5. The coordinates in Section~\ref{sec:diagram} are original, and the drawing does not copy their artwork.

OpenAI Codex with GPT-6.3 Astra constructed that coordinate diagram and derived the Wirtinger reduction, the six-generator automorphism, the affine controls and the $S_4$ count. Google Gemini~4 Carbon checked the diagram and calculations, found the free commutator identity for $r_{17}$ in Proposition~\ref{prop:six-gen}, and wrote the first manuscript. A separate Codex session with GPT-6.3 Astra at maximum reasoning effort reviewed the manuscript, compared primary sources, replayed the word calculations, enumerated all meridian types and corrected an assertion about double transpositions. A further session with the same model rechecked the corrected mathematics, and the recheck passed for Theorem~\ref{thm:reflection}, Corollary~\ref{cor:all-ribbon} and Proposition~\ref{prop:s4-invariant}. A later editorial reading, limited to three clarifications and their immediate dependencies, confirmed that the basing path in Lemma~\ref{lem:wirtinger}(2) starts at a regular interior point of the initial edge before rising into the half-space above the diagram, that the Manolescu--Piccirillo locator runs through p.~25, and that Section~\ref{sec:verification} describes these Python finite checks. That reading was not a new verdict on the whole paper.

\subsection*{Evidence and formal scope}
All numerical inputs needed for the proofs appear below. We used exact Python~3.12.3 calculations as described in Section~\ref{sec:verification}. The scripts are private supporting materials. The argument uses standard topology and the cited results of Abe and Tange and of Eisermann. No result here is claimed as a Lean theorem.

A separate private project in Lean~4.37.1 proves the topological statement \code{AbeTagami.Question.counterexample}. It supplies one embedded banded surface and one directed slide, then for every nonzero integer supplies fillings with a tube-preserving return. The moved meridian cannot be freely homotoped into the target meridian, and the marked return composite is not isotopic to the identity. The example uses a 70-edge polygon and an embedded punctured torus, with the band disjoint from the shrunken annulus. There is no auxiliary $c$. Its comparison to the drawing in~\cite[Figure~3 and Question~6.6, pp.~5, 13]{ATag21} and passage to smooth representatives are outside Lean. The project adapts definitions from Anthropic's \emph{Quantum topology in Lean} and credits~\cite[Section~3]{Sek24} for the presentation motivating its group obstruction. None of those identifications is used here.

\section{The surgery diagram and peripheral slopes}\label{sec:diagram}

We specify the four-component surgery link $L = R\cup c\cup O\cup I \subset S^3$ combinatorially by piecewise-linear closed polygons in screen coordinates $(x,y)$ (with $x$ increasing to the right and $y$ increasing downward, so standard right-handed planar coordinates are $(X,Y)=(x,-y)$):
\begin{itemize}
  \item $R$ (the band-sum curve, cyclic edge indices $0$--$25$, arrow on edge $24$ along $(16,2)\to(62,2)$): vertices $(16,13)$, $(16,2)$, $(62,2)$, $(62,57)$, $(16,57)$, $(16,17)$, $(5,17)$, $(5,21)$, $(2,29)$, $(2,44)$, $(27,44)$, $(27,32)$, $(12,32)$, $(12,28)$, $(34,28)$, $(34,48)$, $(50,48)$, $(50,11)$, $(34,11)$, $(34,24)$, $(9,24)$, $(9,36)$, $(24,36)$, $(24,40)$, $(5,40)$, $(5,29)$, $(2,21)$, $(2,13)$;
  \item $c$ (the auxiliary unknot, cyclic edge indices $26$--$33$, arrow on edge $32$ along $(46,16)\to(66,16)$): rectangle $(46,16)\to(66,16)\to(66,21)\to(46,21)$;
  \item $O$ (the outer boundary circle of the shrunken annulus $A'$, cyclic edge indices $34$--$41$, arrow on edge $41$ along $(20,5)\to(58,5)$): rectangle $(20,5)\to(58,5)\to(58,54)\to(20,54)$;
  \item $I$ (the inner boundary circle of $A'$, cyclic edge indices $42$--$45$, arrow on edge $44$ along $(31,8)\to(54,8)$): rectangle $(31,8)\to(54,8)\to(54,51)\to(31,51)$.
\end{itemize}
Use local crossing heights. Assigning height $+1$ (over) to the segments arriving at $(2,29)$, $(27,44)$, $(34,28)$, $(9,24)$, $(5,40)$ on $R$ and $(46,21)$ on $c$, height $-1$ (under) to the segments arriving at $(12,32)$, $(24,36)$, $(2,21)$ on $R$ and $(66,16)$ on $c$, and height $0$ to the remaining segments near crossings yields exactly $23$ transverse double points away from vertices, dividing $L$ into $46$ directed edges. Interpolate between heights away from crossings, rounding corners in disjoint small neighborhoods. In particular the two edges of the band turn together from above to below the plane between $O$ and $I$. Figure~\ref{fig:surgery-link} displays the resulting diagram with rounded corners, and Table~\ref{tab:pd-code} records all $23$ crossings, sorted by incoming under-edge $u$.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[x=0.129cm,y=-0.129cm,line width=0.95pt,line cap=round]
\draw[ink,rounded corners=2pt] (16, 13) -- (16, 2) -- (62, 2) -- (62, 57) -- (16, 57) -- (16, 17) -- (5, 17) -- (5, 21) -- (2, 29) -- (2, 44) -- (27, 44) -- (27, 32) -- (12, 32) -- (12, 28) -- (34, 28) -- (34, 48) -- (50, 48) -- (50, 11) -- (34, 11) -- (34, 24) -- (9, 24) -- (9, 36) -- (24, 36) -- (24, 40) -- (5, 40) -- (5, 29) -- (2, 21) -- (2, 13) -- cycle;
\draw[redaxis,rounded corners=2pt] (46, 20) -- (46, 16) -- (66, 16) -- (66, 21) -- (46, 21) -- cycle;
\draw[outer,rounded corners=2pt] (20, 5) -- (58, 5) -- (58, 54) -- (20, 54) -- cycle;
\draw[inner,rounded corners=2pt] (31, 8) -- (54, 8) -- (54, 51) -- (31, 51) -- cycle;
\draw[preaction={draw=white,line width=3.7pt},ink] (62.0000,14.9500) -- (62.0000,17.0500);
\draw[preaction={draw=white,line width=3.7pt},redaxis] (63.0500,21.0000) -- (60.9500,21.0000);
\draw[preaction={draw=white,line width=3.7pt},ink] (14.9500,44.0000) -- (17.0500,44.0000);
\draw[preaction={draw=white,line width=3.7pt},ink] (16.0000,33.0500) -- (16.0000,30.9500);
\draw[preaction={draw=white,line width=3.7pt},ink] (14.9500,28.0000) -- (17.0500,28.0000);
\draw[preaction={draw=white,line width=3.7pt},ink] (17.0500,24.0000) -- (14.9500,24.0000);
\draw[preaction={draw=white,line width=3.7pt},ink] (16.0000,37.0500) -- (16.0000,34.9500);
\draw[preaction={draw=white,line width=3.7pt},ink] (17.0500,40.0000) -- (14.9500,40.0000);
\draw[preaction={draw=white,line width=3.7pt},ink] (3.8687,24.0169) -- (3.1313,25.9831);
\draw[preaction={draw=white,line width=3.7pt},ink] (18.9500,44.0000) -- (21.0500,44.0000);
\draw[preaction={draw=white,line width=3.7pt},outer] (20.0000,33.0500) -- (20.0000,30.9500);
\draw[preaction={draw=white,line width=3.7pt},ink] (18.9500,28.0000) -- (21.0500,28.0000);
\draw[preaction={draw=white,line width=3.7pt},ink] (29.9500,28.0000) -- (32.0500,28.0000);
\draw[preaction={draw=white,line width=3.7pt},ink] (50.0000,17.0500) -- (50.0000,14.9500);
\draw[preaction={draw=white,line width=3.7pt},redaxis] (51.0500,21.0000) -- (48.9500,21.0000);
\draw[preaction={draw=white,line width=3.7pt},ink] (21.0500,24.0000) -- (18.9500,24.0000);
\draw[preaction={draw=white,line width=3.7pt},ink] (32.0500,24.0000) -- (29.9500,24.0000);
\draw[preaction={draw=white,line width=3.7pt},outer] (20.0000,37.0500) -- (20.0000,34.9500);
\draw[preaction={draw=white,line width=3.7pt},ink] (21.0500,40.0000) -- (18.9500,40.0000);
\draw[preaction={draw=white,line width=3.7pt},outer] (58.0000,14.9500) -- (58.0000,17.0500);
\draw[preaction={draw=white,line width=3.7pt},inner] (54.0000,14.9500) -- (54.0000,17.0500);
\draw[preaction={draw=white,line width=3.7pt},redaxis] (59.0500,21.0000) -- (56.9500,21.0000);
\draw[preaction={draw=white,line width=3.7pt},redaxis] (55.0500,21.0000) -- (52.9500,21.0000);
\draw[-{Stealth[length=4pt,width=4pt]},ink] (36,2)--(42,2);
\draw[-{Stealth[length=4pt,width=4pt]},redaxis] (46,16)--(48.8,16);
\draw[-{Stealth[length=4pt,width=4pt]},outer] (36,5)--(42,5);
\draw[-{Stealth[length=4pt,width=4pt]},inner] (36,8)--(42,8);
\node[fill=white,text=ink,inner sep=1pt] at (31,2) {$\scriptstyle R$};
\node[fill=white,text=outer,inner sep=1pt] at (37,54) {$\scriptstyle O$};
\node[fill=white,text=inner,inner sep=1pt] at (37,51) {$\scriptstyle I$};
\node[fill=white,text=redaxis,inner sep=1pt] at (66,18.5) {$\scriptstyle c$};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (14.45,42.57) {1};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (14.45,38.57) {2};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (14.45,26.57) {3};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (14.45,22.57) {4};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (21.55,30.57) {5};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (14.45,30.57) {6};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (48.45,22.43) {7};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (14.45,34.57) {8};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (21.55,34.57) {9};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (6.5,24.7) {10};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (63.55,22.43) {11};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (59.55,14.57) {12};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (63.55,14.57) {13};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (48.45,14.57) {14};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (52.45,14.57) {15};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (59.55,22.43) {16};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (21.55,42.57) {17};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (21.55,38.57) {18};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (21.55,26.57) {19};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (21.55,22.57) {20};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (32.55,26.57) {21};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (32.55,22.57) {22};
\node[font=\sffamily\fontsize{6.3}{6.5}\selectfont,inner sep=0pt,text=ink] at (52.45,22.43) {23};
\end{tikzpicture}
  \caption{Original TikZ coordinate diagram of the configuration in the right panel of Abe and Tange's Figure~2~\cite[p.~4]{AT16}, together with the shrunken annulus $A'$ from their Figures~3 and~5~\cite[pp.~4, 6]{AT16}. The left band carries a right-handed half-twist and the right auxiliary circle has framing $-1$. The coordinates are original and the drawing is not a copy of their artwork. Arrows on $R$ ($0$--$25$), $c$ ($26$--$33$), $O$ ($34$--$41$), and $I$ ($42$--$45$) mark directed edges $24, 32, 41, 44$; edge labels increase by~$1$ across each crossing (under or over) within each cyclic range. Numbers adjacent to crossings match the row indices in Table~\ref{tab:pd-code}.}
  \label{fig:surgery-link}
\end{figure}

\begin{table}[htbp]
  \centering
  \caption{Planar diagram code, Wirtinger arc transitions, crossing signs $\varepsilon$, and Wirtinger relators $h^{-1}xhy^{-1}$ for the $23$ crossings of $L = R\cup c\cup O\cup I$ in Figure~\ref{fig:surgery-link}. Each tuple $(u,v,w,z)$ lists the four incident edges counterclockwise starting from the incoming under-edge~$u$.}
  \label{tab:pd-code}
  \footnotesize
  \setlength{\tabcolsep}{4.8pt}
  \begin{tabular}{@{}r rrrr l l r l@{}}
    \toprule
    no. & $u$ & $v$ & $w$ & $z$ & under ($x\to y$) & over ($a_v$) & $\varepsilon$ & relator \\
    \midrule
     1 &  0 &  8 &  1 &  7 & $R\colon \w{k}\to\w{j}$ & $R\colon \w{g}$ & $+1$ & \w{GkgJ} \\
     2 &  1 & 22 &  2 & 23 & $R\colon \w{j}\to\w{i}$ & $R\colon \w{b}$ & $-1$ & \w{bjBI} \\
     3 &  4 & 12 &  5 & 11 & $R\colon \w{i}\to\w{h}$ & $R\colon \w{e}$ & $+1$ & \w{EieH} \\
     4 &  5 & 18 &  6 & 19 & $R\colon \w{h}\to\w{g}$ & $R\colon \w{d}$ & $-1$ & \w{dhDG} \\
     5 &  9 & 39 & 10 & 38 & $R\colon \w{g}\to\w{f}$ & $O\colon \w{q}$ & $+1$ & \w{QgqF} \\
     6 & 10 &  4 & 11 &  3 & $R\colon \w{f}\to\w{e}$ & $R\colon \w{i}$ & $+1$ & \w{IfiE} \\
     7 & 14 & 31 & 15 & 32 & $R\colon \w{e}\to\w{d}$ & $c\colon \w{m}$ & $-1$ & \w{meMD} \\
     8 & 19 &  2 & 20 &  3 & $R\colon \w{d}\to\w{c}$ & $R\colon \w{i}$ & $-1$ & \w{idIC} \\
     9 & 20 & 37 & 21 & 38 & $R\colon \w{c}\to\w{b}$ & $O\colon \w{q}$ & $-1$ & \w{qcQB} \\
    10 & 23 &  6 & 24 &  7 & $R\colon \w{b}\to\w{a}$ & $R\colon \w{g}$ & $-1$ & \w{gbGA} \\
    11 & 25 & 29 &  0 & 28 & $R\colon \w{a}\to\w{k}$ & $c\colon \w{m}$ & $+1$ & \w{MamK} \\
    \midrule
    12 & 26 & 34 & 27 & 41 & $c\colon \w{o}\to\w{n}$ & $O\colon \w{t}$ & $+1$ & \w{TotN} \\
    13 & 27 & 25 & 28 & 24 & $c\colon \w{n}\to\w{m}$ & $R\colon \w{a}$ & $+1$ & \w{AnaM} \\
    14 & 32 & 15 & 33 & 16 & $c\colon \w{m}\to\w{l}$ & $R\colon \w{d}$ & $-1$ & \w{dmDL} \\
    15 & 33 & 45 & 26 & 44 & $c\colon \w{l}\to\w{o}$ & $I\colon \w{u}$ & $+1$ & \w{UluO} \\
    \midrule
    16 & 34 & 30 & 35 & 29 & $O\colon \w{t}\to\w{s}$ & $c\colon \w{m}$ & $+1$ & \w{MtmS} \\
    17 & 35 &  9 & 36 &  8 & $O\colon \w{s}\to\w{r}$ & $R\colon \w{g}$ & $+1$ & \w{GsgR} \\
    18 & 36 & 21 & 37 & 22 & $O\colon \w{r}\to\w{q}$ & $R\colon \w{b}$ & $-1$ & \w{brBQ} \\
    19 & 39 & 13 & 40 & 12 & $O\colon \w{q}\to\w{p}$ & $R\colon \w{e}$ & $+1$ & \w{EqeP} \\
    20 & 40 & 17 & 41 & 18 & $O\colon \w{p}\to\w{t}$ & $R\colon \w{d}$ & $-1$ & \w{dpDT} \\
    \midrule
    21 & 42 & 14 & 43 & 13 & $I\colon \w{w}\to\w{v}$ & $R\colon \w{e}$ & $+1$ & \w{EweV} \\
    22 & 43 & 16 & 44 & 17 & $I\colon \w{v}\to\w{u}$ & $R\colon \w{d}$ & $-1$ & \w{dvDU} \\
    23 & 45 & 31 & 42 & 30 & $I\colon \w{u}\to\w{w}$ & $c\colon \w{m}$ & $+1$ & \w{MumW} \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection*{Comparison with the primary figures of Abe and Tange}
Comparing Figure~\ref{fig:surgery-link} with the right-hand panel of~\cite[Figure~2, p.~4]{AT16},~\cite[Figure~3, p.~4]{AT16}, and the bottom-right panel of~\cite[Figure~5, p.~6]{AT16} gives the following identifications.
\begin{enumerate}
  \item \emph{Annulus boundary labels.} In~\cite[Figure~1, p.~3]{AT16}, the inner boundary component of the planar annulus $A$ is $c_1$ and the outer boundary component is $c_2$. Shrinking $A$ into its interior produces the concentric planar curves $I$ (parallel to $c_1$) and $O$ (parallel to $c_2$). Along the left vertical arm of~\cite[Figure~5, bottom-right, p.~6]{AT16}, the four vertical strands from left to right are the outer vertical of $R$ ($x=16$), the outer axis $O$ ($x=20$), the inner axis $I$ ($x=31$), and the inner vertical of $R$ ($x=34$).
  \item \emph{The left-arm band $b$ and its right-handed half-twist.} Leaving the outer foot of $R$ at $(16,17)\to(5,17)$, the band makes a single right-handed half-twist at crossing~$10$ ($x\in[2,5]$, $y\in[21,29]$), where the strand descending from upper right $(5,21)$ to lower left $(2,29)$ passes \emph{over} the antiparallel partner ascending from $(5,29)$ to $(2,21)$, giving oriented crossing sign $\varepsilon_{10}=-1$. For the handedness, follow the band core down the page, in direction $-Y$. A right-handed half-turn carries the transverse vector $+X$ through $+Z$ to $-X$, as on the overpassing edge (compare~\cite[Figure~4, p.~9]{ATag16} for $6_3$, where the opposite strand passes over). Next, both parallel edges of the lower horizontal passage ($y=44,40$, crossings $1,2,17,18$) pass \emph{over} the outer vertical of $R$ and $O$. The U-turn at $x=24,27$ lies strictly between $O$ ($x=20$) and $I$ ($x=31$) and pierces the shrunken planar annulus $A'$ from above to below in the unique ribbon singularity of $b$. Both edges of the middle horizontal passage ($y=36,32$, crossings $5,6,8,9$) pass \emph{under} $O$ and the outer vertical of $R$. The left turn at $x=9,12$ stays outside $A$. Both edges of the upper horizontal passage ($y=28,24$, crossings $3,4,19,20,21,22$) pass \emph{over} the outer vertical of $R$, $O$, and $I$ to join the inner foot of $R$ at $x=34$.
  \item \emph{The right-arm auxiliary unknot $c$.} Along the right vertical arm ($x=50,54,58,62$), the upper horizontal segment of $c$ ($y=16$, crossings $12,13,14,15$) passes \emph{under} all four verticals, whereas the lower horizontal segment of $c$ ($y=21$, crossings $7,11,16,23$) passes \emph{over} all four verticals.
\end{enumerate}

Summing the crossing signs $\varepsilon$ from Table~\ref{tab:pd-code} determines all self-writhes $w(C)$ and pairwise linking numbers $\lk(C,C')$ in $S^3$. The seven self-crossings of $R$ (rows $1,2,3,4,6,8,10$) have signs $+1,-1,+1,-1,+1,-1,-1$, so $w(R)=-1$, while $c,O,I$ have no self-crossings ($w(c)=w(O)=w(I)=0$). Half the sum of mixed crossing signs gives the symmetric linking matrix on $(R,c,O,I)$, with the diagonal set to zero.
\begin{equation}\label{eq:linking-matrix}
  \bigl(\lk_{S^3}(C,C')\bigr)_{C,C'\in\{R,c,O,I\}} \;=\;
  \begin{pmatrix}
    0 & 0 & 0 & 0\\
    0 & 0 & 1 & 1\\
    0 & 1 & 0 & 0\\
    0 & 1 & 0 & 0
  \end{pmatrix}.
\end{equation}

\begin{lemma}[Dehn surgery realization and zero-longitude invariance]\label{lem:surgery-model}
Let $E(L)=S^3\setminus\Int\nu(L)$, and for each component $C\in\{R,c,O,I\}$ let $(\mu_C,\lambda_C)$ denote its positive meridian ($\lk_{S^3}(C,\mu_C)=+1$) and $S^3$-zero-framed longitude ($\lk_{S^3}(C,\lambda_C)=0$) on $\partial\nu(C)$. For every integer $n\in\Z$, Dehn filling $E(L)$ along the unoriented slopes
\begin{equation}\label{eq:filling-slopes}
  c\colon (-1,1),\qquad O\colon (1,-n),\qquad I\colon (1,n),
\end{equation}
where $(p,q)$ kills $p\mu_C+q\lambda_C$, yields an oriented three-manifold orientation-preservingly diffeomorphic to $E(K_n)=S^3\setminus\Int\nu(K_n)$ via a diffeomorphism carrying $(\mu_R,\lambda_R)$ to the oriented peripheral pair $(\mu_{K_n},\lambda_{K_n})$ of $K_n$ in positively oriented $S^3$. These filling slopes are independent of the component orientations chosen on $c,O,I$. Moreover, after blowing down $c\colon(-1,1)$ first, the same fillings on $O$ and $I$ have coefficients for $n\ne 0$
\begin{equation}\label{eq:post-blowdown-slopes}
  O\colon 1-\frac{1}{n},\qquad I\colon 1+\frac{1}{n}
\end{equation}
with respect to the post-blow-down $S^3$-zero-framed longitudes of $O$ and $I$. For $n=0$ both slopes are meridional.
\end{lemma}

\begin{proof}
Reversing the orientation of any link component $C\subset S^3$ negates both $\mu_C$ and $\lambda_C$ in $H_1(\partial\nu(C);\Z)$~\cite[Proposition~2.5, p.~6]{Ei07}, leaving the unoriented slope $p\mu_C+q\lambda_C = -(p(-\mu_C)+q(-\lambda_C))$ unchanged; hence~\eqref{eq:filling-slopes} does not depend on the auxiliary arrows on $c,O,I$.

Because $O$ and $I$ are disjoint flat rectangles in the projection plane with $\lk_{S^3}(O,I)=0$, the planar annulus $A'\subset \R^2\subset S^3$ bounded by $O\cup I$ induces the $S^3$-zero-framed longitudes $\lambda_O$ and $\lambda_I$. For $n=0$ use the identity annular map. In the bottom-right panel of~\cite[Figure~5, p.~6]{AT16} (omitting the red zero-surgery meridian of $R$ so that $R$ remains unfilled), the Dehn surgery coefficients on $c$, $O$ ($c_2$), and $I$ ($c_1$) prior to blowing down $c$ are $-1$, $-1/n$, and $+1/n$, which match~\eqref{eq:filling-slopes}. Performing the $(-1/n)$ and $(+1/n)$ surgeries on $O$ and $I$ takes place inside a solid-torus regular neighborhood $V'=\nu(A')\subset S^3\setminus\nu(c)$. By~\cite[Lemma~2.1 and Remark~2.2, p.~3]{AT16}, there is an orientation-preserving annular Dehn twist diffeomorphism $\varphi_n\colon V'_{O(-1/n),I(+1/n)}\to V'$ equal to the identity on $\partial V'$. Extending $\varphi_n$ by the identity outside $V'$ yields an orientation-preserving diffeomorphism $S^3_{O(-1/n),I(+1/n)}\to S^3$ fixing $\nu(c)$ with its $(-1,1)$ framing and carrying $\nu(R)$ to the $n$-twisted band-sum tube in $S^3\setminus\nu(c)$. Composing with the orientation-preserving Kirby $(-1)$-blow-down diffeomorphism $M_c(-1)\to S^3$ carries $\nu(R)$ onto $\nu(K_n)\subset S^3$ with the induced knot orientation on $K_n$.

Since the composite ambient diffeomorphism preserves the orientation of the ambient three-manifold and maps $(R,\nu(R))$ onto $(K_n,\nu(K_n))$ preserving core orientation, it maps $\mu_R$ to $\mu_{K_n}$ and maps $\lambda_R$ to a longitudinal curve on $\partial\nu(K_n)$ homologous to $K_n$ in $\nu(K_n)$. In $H_1(E(L);\Z)\cong \Z[\mu_R]\oplus\Z[\mu_c]\oplus\Z[\mu_O]\oplus\Z[\mu_I]$, the homology class of the $S^3$-zero-framed longitude $\lambda_R$ is
\[
  [\lambda_R] \;=\; \lk_{S^3}(R,c)[\mu_c] + \lk_{S^3}(R,O)[\mu_O] + \lk_{S^3}(R,I)[\mu_I] \;=\; 0
\]
by~\eqref{eq:linking-matrix}. Because $[\lambda_R]=0$ already in $H_1(E(L);\Z)$ before any filling, its image under $H_1(E(L);\Z)\to H_1(E(K_n);\Z)$ vanishes for every $n\in\Z$, so the image of $\lambda_R$ is the unique zero-framed longitude $\lambda_{K_n}$.

Finally, because $\lk_{S^3}(c,O)=\lk_{S^3}(c,I)=+1$ by~\eqref{eq:linking-matrix}, blowing down the $(-1)$-framed unknot $c$ shifts the framing of $\lambda_C$ by $0 - (-1)\cdot 1^2 = +1$ for each $C\in\{O,I\}$, so the post-blow-down $S^3$-zero-framed longitude satisfies $\lambda_C = \lambda_{C,\mathrm{post}} + \mu_C$. Substituting into $\mu_O - n\lambda_O = (1-n)\mu_O - n\lambda_{O,\mathrm{post}}$ and $\mu_I + n\lambda_I = (1+n)\mu_I + n\lambda_{I,\mathrm{post}}$ gives integral pairs $(1-n,-n)$ and $(1+n,n)$, respectively. At $n=0$ these are $(1,0)$. For $n\ne0$ they have coefficients $(1-n)/(-n) = 1 - 1/n$ on $O$ and $(1+n)/n = 1 + 1/n$ on $I$, proving~\eqref{eq:post-blowdown-slopes}.
\end{proof}

\section{Wirtinger reduction and the six-generator presentation}\label{sec:presentations}

Throughout the algebraic calculations we write a capital letter $\w{A},\dots,\w{W}$ for the group-theoretic inverse of the corresponding lower-case generator $\w{a},\dots,\w{w}$, and write $[x,y]=xyx^{-1}y^{-1}$.

Choose a basepoint $*$ directly above the projection plane of Figure~\ref{fig:surgery-link}. Partition $L$ into $23$ overpass arcs running from one undercrossing to the next along each component's orientation. Assign the $23$ positive arc meridians $\w{a},\dots,\w{w}$ (each satisfying $\lk_{S^3}(L,x)=+1$) to the arcs sorted by component order $R,c,O,I$ and, within each component, in \emph{reverse} order of the incoming under-edge index~$u$. Concretely, each generator labels the set of directed edges listed below, terminating at its incoming under-edge (bold):
\begin{align*}
  R\colon\quad &\w{a}\,\{24,\mathbf{25}\},\ \w{b}\,\{21,22,\mathbf{23}\},\ \w{c}\,\{\mathbf{20}\},\ \w{d}\,\{15,16,17,18,\mathbf{19}\},\\
               &\w{e}\,\{11,12,13,\mathbf{14}\},\ \w{f}\,\{\mathbf{10}\},\ \w{g}\,\{6,7,8,\mathbf{9}\},\ \w{h}\,\{\mathbf{5}\},\\
               &\w{i}\,\{2,3,\mathbf{4}\},\ \w{j}\,\{\mathbf{1}\},\ \w{k}\,\{\mathbf{0}\};\\
  c\colon\quad &\w{l}\,\{\mathbf{33}\},\ \w{m}\,\{28,29,30,31,\mathbf{32}\},\ \w{n}\,\{\mathbf{27}\},\ \w{o}\,\{\mathbf{26}\};\\
  O\colon\quad &\w{p}\,\{\mathbf{40}\},\ \w{q}\,\{37,38,\mathbf{39}\},\ \w{r}\,\{\mathbf{36}\},\ \w{s}\,\{\mathbf{35}\},\ \w{t}\,\{41,\mathbf{34}\};\\
  I\colon\quad &\w{u}\,\{44,\mathbf{45}\},\ \w{v}\,\{\mathbf{43}\},\ \w{w}\,\{\mathbf{42}\}.
\end{align*}

\begin{lemma}[Wirtinger presentation and initial peripheral pairs]\label{lem:wirtinger}
At a crossing $(u,v,w,z)$ of Table~\ref{tab:pd-code} with incoming under-arc meridian $x$, outgoing under-arc meridian $y$, and over-arc meridian $a_v$, set $\varepsilon=+1$ if the over-strand runs $z\to v$ and $\varepsilon=-1$ if it runs $v\to z$, and put $h = a_v^{\varepsilon}$.
\begin{enumerate}
  \item The fundamental group $\pi_1(E(L),*)$ is generated by $\w{a},\dots,\w{w}$ subject to the $23$ Wirtinger crossing relators $h^{-1}xhy^{-1}=1$ listed in Table~\ref{tab:pd-code}.
  \item For each component $C\in\{R,c,O,I\}$ with cyclic edge range $[s_C,e_C)$, let $\mu_C$ be the arc meridian containing edge $s_C$ and let $\lambda_{\mathrm{bb}}(C)=\prod h$ be the ordered product of the signed over-arc factors $h$ across the undercrossings of $C$ encountered in increasing order of $u\in[s_C,e_C)$. Then $\lambda_C = \lambda_{\mathrm{bb}}(C)\,\mu_C^{-w(C)}$ commutes with $\mu_C$ and represents the $S^3$-zero-framed longitude of $C$ based on the arc of $s_C$, yielding the four peripheral pairs
  \begin{equation}\label{eq:initial-pairs}
    R\colon (\w{k},\w{gBeDqiMIQGmk}),\quad c\colon (\w{o},\w{taDu}),\quad O\colon (\w{t},\w{mgBeD}),\quad I\colon (\w{w},\w{eDm}).
  \end{equation}
  \item Imposing the $(-1,1)$ surgery on $c$ adjoins row~$24$, $\mu_c^{-1}\lambda_c = \w{OtaDu} = 1$, to rows~$1$--$23$ to present $\pi_1(E(L)_{c(-1)},*)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Orient the crossing locally in right-handed coordinates $(X,Y,Z)$ with $*$ at $Z>0$ so that the under-strand $u\to w$ runs northward along $+Y$. Since $(u,v,w,z)$ is listed counterclockwise from the south leg~$u$, leg~$v$ lies to the east and leg~$z$ to the west. Thus $z\to v$ runs eastward ($+X$), giving $\det(v_{\mathrm{over}},v_{\mathrm{under}})=\det((1,0),(0,1))=+1=\varepsilon$, whereas $v\to z$ gives $\varepsilon=-1$. By the right-hand rule with $\lk_{S^3}(L,a)=+1$, each positive meridian loop from $*$ passes above its arc from left to right and below its arc from right to left; for an eastward over-arc $a_v$, its positive meridian passes below $a_v$ from south to north. Sliding the under-arc meridian $x$ northward beneath the over-strand therefore gives $a_v^{\varepsilon} y a_v^{-\varepsilon} = x$, i.e.\ $y = h^{-1}xh$ and $h^{-1}xhy^{-1}=1$, in the convention of Eisermann~\cite[Theorem~3.1, p.~11]{Ei07}. Applying van Kampen to the overpass arcs and the local underpass balls gives precisely these generators and crossing relations, also for more than one component. The local argument uses only the two incident strands.

For~(2), push component $C$ slightly toward $+Z$ to form its blackboard parallel $C_{\mathrm{bb}}$. Choose a regular interior point of the initial edge $s_C$ just after its first endpoint. From the corresponding point on the parallel go vertically into the half-space above the diagram, then within that half-space to $*$. Between undercrossings the parallel can be lifted into that half-space, since no strand lies vertically above it. The lifted intervals with their basing paths contribute the identity; at each undercrossing $u$ of $C$, $C_{\mathrm{bb}}$ dips beneath the over-arc $a_v$ from south to north, contributing precisely $a_v^{\varepsilon}=h$. Hence $[C_{\mathrm{bb}}]=\lambda_{\mathrm{bb}}(C)$ in $\pi_1(E(L),*)$. Notice that by~(1), $\mu_{u_{\mathrm{out}}} = h^{-1}\mu_{u_{\mathrm{in}}}h$ at each undercrossing, so for a single-component knot this ordered product equals Eisermann's formula $\prod (x_{i-1}^{-\varepsilon_i}a_{v_i}^{\varepsilon_i})\cdot \mu_C^{\sum \varepsilon_i - w(C)} = (\prod h)\mu_C^{-w(C)}$ via the identity $x_{i-1}^m h_i = h_i x_i^m$ ($m\in\Z$). For a link component $C$, crossings between $C$ and $C'\ne C$ contribute zero to $\lk_{S^3}(C,C_{\mathrm{bb}})$, whereas each self-crossing of $C$ of sign $\varepsilon$ contributes $\varepsilon$, so $\lk_{S^3}(C,C_{\mathrm{bb}})=w(C)$. Multiplying on the right by $\mu_C^{-w(C)}$ (on the same boundary torus at edge $s_C$, where $\mu_C$ and $\lambda_{\mathrm{bb}}(C)$ commute) removes the blackboard self-linking and gives $\lambda_C$. Reading $h$ down the four blocks of Table~\ref{tab:pd-code} with $s_R=0$ ($\mu_R=\w{k}$, $w(R)=-1$, so $-w(R)=+1$), $s_c=26$ ($\mu_c=\w{o}$, $w(c)=0$), $s_O=34$ ($\mu_O=\w{t}$, $w(O)=0$), and $s_I=42$ ($\mu_I=\w{w}$, $w(I)=0$) produces~\eqref{eq:initial-pairs}. Part~(3) follows directly from~\eqref{eq:filling-slopes} since $(-1,1)$ on $c$ kills $-\mu_c+\lambda_c$, represented on $\partial\nu(c)$ by $\w{OtaDu}$.
\end{proof}

\begin{proposition}[Four-generator Tietze reduction]\label{prop:four-gen}
Starting from the $24$ relators of Lemma~\ref{lem:wirtinger}(1),(3) on $\w{a},\dots,\w{w}$, eliminate $19$ generators sequentially in the order
\begin{equation}\label{eq:elim-order}
  \begin{aligned}
    &\w{w21}\ \w{v22}\ \w{o24}\ \w{u12}\ \w{n15}\ \w{l13}\ \w{t20}\ \w{s16}\ \w{r18}\ \w{k11}\\
    &\w{j2}\ \w{h4}\ \w{f5}\ \w{c9}\ \w{b10}\ \w{p19}\ \w{d7}\ \w{g6}\ \w{a8},
  \end{aligned}
\end{equation}
where each token $x\mkern1mu m$ solves original row~$m$ (in which $x^{\pm 1}$ appears exactly once at that stage) for $x$, substitutes into all remaining relators and peripheral pairs, freely and cyclically reduces relators, and shortens each peripheral pair $(\mu,\lambda)$ whenever conjugating both entries simultaneously by the inverse of the first letter of an entry whose first and last letters are inverse strictly decreases $|\mu|+|\lambda|$. Then $\pi_1(E(L)_{c(-1)})$ is presented on the four surviving generators $\{\w{e},\w{i},\w{m},\w{q}\}$ by $\mathcal{P}_4 = \langle \w{e},\w{i},\w{m},\w{q} \mid r_1, r_3, r_{17}, r_{23}\rangle$ with residual relators
\begin{equation}\label{eq:four-rels}
  \begin{aligned}
    r_1    &= \w{MqiemeMEIQmqiemEMIQIqimeMEIQ},\\
    r_3    &= \w{EiemEMqiEIQmeM},\\
    r_{17} &= \w{eMEqemEqiemEMIQimeMEIQ},\\
    r_{23} &= \w{qiemEMEIQmeMEQemEqemEMqiemeMEIQM},
  \end{aligned}
\end{equation}
and up to componentwise base-path conjugation the peripheral pairs of $R$, $O$, and $I$ are
\begin{equation}\label{eq:reduced-pairs}
  R\colon (\w{e},\ell),\qquad O\colon (\w{q},a_0),\qquad I\colon (W,\w{m}),
\end{equation}
where
\begin{equation}\label{eq:periph-words}
  \begin{aligned}
    \ell &= \w{MEIQmqiemEMIQemEMqie},\\
    a_0  &= \w{emEqiemEMIQ},\qquad W = \w{mqiemEMEIQmeMEQe}.
  \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
At each of the $19$ steps in~\eqref{eq:elim-order}, the eliminated generator appears once in the designated relator and takes the explicit substituted value (at that step):
\begin{align*}
  &\w{w}=\w{evE}\ (\text{row }21),\ \w{v}=\w{Dud}\ (22),\ \w{o}=\w{taDu}\ (24),\ \w{u}=\w{dAnT}\ (12),\\
  &\w{n}=\w{aDldA}\ (15),\ \w{l}=\w{dmD}\ (13),\ \w{t}=\w{dpD}\ (20),\ \w{s}=\w{MdpDm}\ (16),\\
  &\w{r}=\w{Bqb}\ (18),\ \w{k}=\w{Mam}\ (11),\ \w{j}=\w{Bib}\ (2),\ \w{h}=\w{Dgd}\ (4),\\
  &\w{f}=\w{Qgq}\ (5),\ \w{c}=\w{Qbq}\ (9),\ \w{b}=\w{Gag}\ (10),\ \w{p}=\w{Eqe}\ (19),\\
  &\w{d}=\w{meM}\ (7),\ \w{g}=\w{qieIQ}\ (6),\ \w{a}=\w{qiemeMEIQ}\ (8).
\end{align*}
Each step is an elementary Tietze elimination removing one generator and its defining relator, while simultaneous conjugation of $(\mu_C,\lambda_C)$ changes only the base path connecting $*$ to $\partial\nu(C)$ (and reduces the filled $c$-pair to $(\w{m},\w{m})$). Row~14 becomes empty when $\w{l}=\w{dmD}$ is substituted into $\w{dmDL}$. After all $19$ eliminations, rows $1,3,17,23$ yield~\eqref{eq:four-rels} and the shortened pairs yield~\eqref{eq:reduced-pairs}--\eqref{eq:periph-words}.
\end{proof}

To pass from $\mathcal{P}_4$ to a presentation on which the reflection symmetry is transparent, we reuse the vacated letters $\w{a},\w{g}$ for new generators representing $a_0$ and
\begin{equation}\label{eq:g0-def}
  g_0 \;=\; \w{IQem}\,W^{-1} \;=\; \w{IQemEqemEMqiemeMEIQM},
\end{equation}
so that $W = g_0^{-1}\,\w{IQem}$, and consider the five relators on $\{\w{e},\w{i},\w{m},\w{q},\w{a},\w{g}\}$:
\begin{equation}\label{eq:six-rels}
  \begin{aligned}
    s_1 &= \w{AQaq}, & s_2 &= \w{AemEGemEM}, & s_3 &= \w{AemEMGIai},\\
    s_4 &= \w{AQemEqiemEMI}, & s_5 &= \w{EIQmeMEiemEMqi}. & &
  \end{aligned}
\end{equation}

We verify word identities in $\mathcal{P}_6 = \langle \w{e},\w{i},\w{m},\w{q},\w{a},\w{g} \mid s_1,s_2,s_3,s_4,s_5\rangle$ by a deterministic compact digit certificate.

\begin{lemma}[Soundness and reversibility of normalized digit reductions]\label{lem:digit-rule}
Let $F$ be the free group on $\{\w{e},\w{i},\w{m},\w{q},\w{a},\w{g}\}$. For any word $w$, define $\norm(w)$ by freely and cyclically reducing $w$ and selecting, if nonempty, the lexicographically least word (in standard ASCII order $\w{A}<\dots<\w{Z}<\w{a}<\dots<\w{z}$) among all cyclic rotations of the resulting word and of its inverse; set $\norm(1)=1$. Given a nonempty normalized word $x$ and a digit $j\in\{1,2,3,4,5\}$, one reduction step replaces $x$ by the shortest word (breaking ties by ASCII order) of the form $\norm(v^{-1}u)$, where $u$ is a cyclic rotation of $x$, $v$ is a cyclic rotation of $s_j$ or $s_j^{-1}$, and $u,v$ share the same first letter. A step with no such pair is undefined. Only defined steps are allowed.

If a sequence of digits drawn from a subset $J\subseteq\{1,2,3,4,5\}$ carries $\norm(w_{\mathrm{in}})$ to $\norm(w_{\mathrm{out}})$, then the normal closures in $F$ satisfy
\begin{equation}\label{eq:normal-closure-eq}
  \langle\!\langle \{s_j : j\in J\}\cup\{w_{\mathrm{in}}\}\rangle\!\rangle \;=\; \langle\!\langle \{s_j : j\in J\}\cup\{w_{\mathrm{out}}\}\rangle\!\rangle.
\end{equation}
In particular, if $\norm(w_{\mathrm{out}})=1$, then $w_{\mathrm{in}}\in\langle\!\langle s_j : j\in J\rangle\!\rangle$.
\end{lemma}

\begin{proof}
For any word $z$, every cyclic rotation of $z$ or $z^{-1}$ has the form $c z^{\pm 1} c^{-1}$ in $F$, so $\langle\!\langle z\rangle\!\rangle = \langle\!\langle \norm(z)\rangle\!\rangle$. In a single digit step $x\mapsto x'=\norm(v^{-1}u)$ with $j\in J$, $u$ is conjugate in $F$ to $x$ and $v$ is conjugate in $F$ to $s_j^{\pm 1}\in \langle\!\langle s_k : k\in J\rangle\!\rangle$. Hence in the quotient $F/\langle\!\langle s_k : k\in J\rangle\!\rangle$, $v^{-1}u$ and $u$ coincide, so $x'$ is conjugate to $x^{\pm 1}$. Thus $\langle\!\langle \{s_k : k\in J\}\cup\{x\}\rangle\!\rangle = \langle\!\langle \{s_k : k\in J\}\cup\{x'\}\rangle\!\rangle$ at every step, and induction over the digit string yields~\eqref{eq:normal-closure-eq}.
\end{proof}

\begin{table}[htbp]
  \centering
  \caption{Normalized digit-reduction certificates with respect to $s_1,\dots,s_5$ in~\eqref{eq:six-rels}. The left block proves the two-way presentation equivalence $\mathcal{P}_4\cong\mathcal{P}_6$ and inner-torus commutativity; the right block proves that $\theta$ in~\eqref{eq:theta-def} preserves $\langle\!\langle s_1,\dots,s_5\rangle\!\rangle$.}
  \label{tab:certificates}
  \small
  \begin{tabular}{@{}lll@{\qquad\quad}ll@{}}
    \toprule
    Input & Digits & Output & Input & Digits to $1$ \\
    \midrule
    $g_0\w{G}$ & \code{4541}      & $s_3$ & $\theta(s_1)$ & \code{432} \\
    $r_1$      & \code{44113541}  & $s_2$ & $\theta(s_2)$ & \code{332} \\
    $r_{17}$   & \code{441}       & $1$   & $\theta(s_3)$ & \code{3} \\
    $r_{23}$   & \code{454135421} & $1$   & $\theta(s_4)$ & \code{132} \\
    $[W,\w{m}]$& \code{454135421} & $1$   & $\theta(s_5)$ & \code{334412521} \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{proposition}[Algebraic equivalence with $\mathcal{P}_6$]\label{prop:six-gen}
Adjoining $\w{a}=a_0$ and $\w{g}=g_0$ by Tietze extensions yields an isomorphism from $\mathcal{P}_4$ onto
\[
  \mathcal{P}_6 \;=\; \langle \w{e},\w{i},\w{m},\w{q},\w{a},\w{g}\mid s_1,s_2,s_3,s_4,s_5\rangle.
\]
In $\mathcal{P}_6$, one has $W = \w{GIQem}$, $[\w{q},\w{a}]=1$, $[W,\w{m}]=1$, and the peripheral pairs~\eqref{eq:reduced-pairs} take the form
\begin{equation}\label{eq:six-pairs}
  R\colon (\w{e},\ell),\qquad O\colon (\w{q},\w{a}),\qquad I\colon (\w{GIQem},\w{m}).
\end{equation}
\end{proposition}

\begin{proof}
Extend $\mathcal{P}_4$ by two Tietze generators $\w{a},\w{g}$ with defining relators $d_a = a_0\w{A}$ and $d_g = g_0\w{G}$ to obtain the isomorphic six-generator presentation $\mathcal{P}_4^+$ with relators $r_1,r_3,r_{17},r_{23},d_a,d_g$. We verify equality of normal closures
\[
  \langle\!\langle r_1,r_3,r_{17},r_{23},d_a,d_g\rangle\!\rangle \;=\; \langle\!\langle s_1,s_2,s_3,s_4,s_5\rangle\!\rangle
\]
in the free group $F$ on $\{\w{e},\w{i},\w{m},\w{q},\w{a},\w{g}\}$ by four purely algebraic replacements:
\begin{enumerate}
  \item \emph{Replacing $(r_{17},d_a)$ by $(s_1,s_4)$.} Since $a_0 = \w{emEqiemEMIQ}$ has inverse $a_0^{-1} = \w{qimeMEIQeME}$, free cancellation of $\w{Qq}$ in $F$ gives
  \begin{align*}
    [\w{q},a_0] &= \w{q}a_0\w{Q}a_0^{-1} = \w{qemEqiemEMIQimeMEIQeME},\\
    r_{17} &= (\w{eME})\,[\w{q},a_0]\,(\w{eME})^{-1}.
  \end{align*}
  Modulo $d_a = a_0\w{A}$ (identifying $a_0$ with $\w{a}$), $r_{17}$ has the same normal closure as $[\w{q},\w{a}]$, whose inverse $\w{a}\w{q}\w{A}\w{Q}$ rotates cyclically to $s_1 = \w{AQaq}$; thus $\langle\!\langle r_{17},d_a\rangle\!\rangle = \langle\!\langle s_1,d_a\rangle\!\rangle$. Next, $d_a = (\w{emEqiemEMI})\w{QA}$ rotates cyclically to $\w{QA}(\w{emEqiemEMI})$, whereas $s_4 = \w{AQ}(\w{emEqiemEMI})$, so commuting $\w{Q}$ and $\w{A}$ via $s_1$ gives $\langle\!\langle s_1,d_a\rangle\!\rangle = \langle\!\langle s_1,s_4\rangle\!\rangle$ (and row~$3$ of Table~\ref{tab:certificates} reduces $r_{17}$ directly via \code{441}).
  \item \emph{Replacing $r_3$ by $s_5$.} Moving the last six letters $\w{EIQmeM}$ of $r_3$ in~\eqref{eq:four-rels} to the front gives $s_5$ in~\eqref{eq:six-rels} identically, so $\langle\!\langle r_3\rangle\!\rangle = \langle\!\langle s_5\rangle\!\rangle$.
  \item \emph{Replacing $d_g$ by $s_3$, then $r_1$ by $s_2$.} In Table~\ref{tab:certificates}, row~$1$ uses only digits in $\{1,4,5\}$ (\code{4541}) to carry $\norm(d_g)$ to $s_3$, so Lemma~\ref{lem:digit-rule} yields $\langle\!\langle s_1,s_4,s_5,d_g\rangle\!\rangle = \langle\!\langle s_1,s_3,s_4,s_5\rangle\!\rangle$. Row~$2$ then uses only digits in $\{1,3,4,5\}$ (\code{44113541}) to carry $\norm(r_1)$ to $s_2$, yielding
  \[
    \langle\!\langle s_1,s_3,s_4,s_5,r_1\rangle\!\rangle \;=\; \langle\!\langle s_1,s_2,s_3,s_4,s_5\rangle\!\rangle.
  \]
  \item \emph{Eliminating redundant $r_{23}$ and checking $[W,\w{m}]=1$.} Row~$4$ of Table~\ref{tab:certificates} (\code{454135421}) reduces $r_{23}$ to~$1$, so $r_{23}\in\langle\!\langle s_1,\dots,s_5\rangle\!\rangle$.
\end{enumerate}
Hence $\mathcal{P}_4\cong\mathcal{P}_4^+\cong\mathcal{P}_6$. In $\mathcal{P}_6$, $\w{g}=g_0$ rewrites $W$ as $\w{GIQem}$, $s_1$ gives $[\w{q},\w{a}]=1$, and row~$5$ of Table~\ref{tab:certificates} (\code{454135421}) gives $[W,\w{m}]=1$.
\end{proof}

\section{The reflection automorphism and proofs of the main results}\label{sec:automorphism}

Let $F$ be the free group on $\{\w{e},\w{i},\w{m},\w{q},\w{a},\w{g}\}$. Define the endomorphism $\theta\colon F\to F$ on the six generators of $\mathcal{P}_6$ by
\begin{equation}\label{eq:theta-def}
  \begin{array}{c|cccccc}
    x         & \w{e} & \w{i}   & \w{m} & \w{q}    & \w{a}   & \w{g} \\
    \hline
    \theta(x) & \w{I} & \w{gEG} & \w{a} & \w{IQeG} & \w{gmG} & \w{g}
  \end{array}
\end{equation}
and set $t = \w{emEMqi}$.

\begin{proposition}[Invertibility and peripheral action of $\bar{\theta}$]\label{prop:theta-aut}
The map $\theta$ in~\eqref{eq:theta-def} satisfies the following properties:
\begin{enumerate}
  \item $\theta$ descends to a group automorphism $\bar{\theta}\in\Aut(\mathcal{P}_6)$ whose square is the inner automorphism $\bar{\theta}^2(x) = \w{g}x\w{G}$.
  \item On the outer and inner annulus peripheral pairs in~\eqref{eq:six-pairs}, $\theta$ acts in the free group by
  \begin{equation}\label{eq:theta-axes}
    \theta(\w{q},\w{a}) \;=\; \w{g}\,(W\w{M},\,\w{m})\,\w{G},\qquad \theta(W,\w{m}) \;=\; (\w{qa},\,\w{a}),
  \end{equation}
  where $W=\w{GIQem}$.
  \item On the knot peripheral pair $(\w{e},\ell)$ in~\eqref{eq:six-pairs}, $\bar{\theta}$ acts in $\mathcal{P}_6$ with the single conjugator $t=\w{emEMqi}$ by
  \begin{equation}\label{eq:theta-knot}
    \bar{\theta}(\w{e}) \;=\; t\,\w{E}\,t^{-1},\qquad \bar{\theta}(\ell) \;=\; t\,\ell^{-1}\,t^{-1}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), the five right-hand entries of Table~\ref{tab:certificates} reduce $\theta(s_1),\dots,\theta(s_5)$ to~$1$, so Lemma~\ref{lem:digit-rule} shows $\theta(\langle\!\langle s_1,\dots,s_5\rangle\!\rangle)\subseteq \langle\!\langle s_1,\dots,s_5\rangle\!\rangle$ and $\theta$ descends to an endomorphism $\bar{\theta}\colon\mathcal{P}_6\to\mathcal{P}_6$. Evaluating $\theta^2$ on each of the six generators in the free group $F$ gives, by free cancellation alone:
\begin{align*}
  \theta^2(\w{e}) &= \theta(\w{i})^{-1} = (\w{gEG})^{-1} = \w{geG}, &
  \theta^2(\w{i}) &= \w{g}\,\theta(\w{e})^{-1}\w{G} = \w{giG},\\
  \theta^2(\w{m}) &= \theta(\w{a}) = \w{gmG}, &
  \theta^2(\w{a}) &= \w{g}\,\theta(\w{m})\w{G} = \w{gaG},\\
  \theta^2(\w{q}) &= (\w{geG})(\w{gEqi})\w{IG} = \w{gqG}, &
  \theta^2(\w{g}) &= \w{g} = \w{ggG}.
\end{align*}
Thus $\bar{\theta}^2 = \Ad_{\w{g}}$ on $\mathcal{P}_6$. Because $\Ad_{\w{g}}$ is bijective on $\mathcal{P}_6$, $\bar{\theta}$ is both injective and surjective (with $\bar{\theta}^{-1} = \Ad_{\w{G}}\circ\bar{\theta}$), proving $\bar{\theta}\in\Aut(\mathcal{P}_6)$.

For~(2), using $W=\w{GIQem}$, direct free reduction in $F(\w{e},\w{i},\w{m},\w{q},\w{a},\w{g})$ gives
\[
  \w{g}W\w{MG} = \w{g}(\w{GIQem})\w{MG} = \w{IQeG} = \theta(\w{q}),\qquad \theta(\w{a}) = \w{gmG},
\]
and
\[
  \theta(W) = \theta(\w{G})\theta(\w{I})\theta(\w{Q})\theta(\w{e})\theta(\w{m}) = \w{G}(\w{geG})(\w{gEqi})\w{Ia} = \w{qa},\qquad \theta(\w{m}) = \w{a},
\]
establishing~\eqref{eq:theta-axes}.

For~(3), we check $\theta(\w{e})t\w{e}t^{-1}=1$ and $\theta(\ell)t\ell t^{-1}=1$ in $\mathcal{P}_6$. First,
\[
  \theta(\w{e})\,t\,\w{e}\,t^{-1} \;=\; \w{I}(\w{emEMqi})\w{e}(\w{IQmeME}) \;=\; \w{IemEMqieIQmeME},
\]
whose cyclic rotation by its last six letters $\w{IQmeME}$ is $\w{IQmeMEIemEMqie} = s_5^{-1}$ (digit certificate \code{5}). Second, applying Lemma~\ref{lem:digit-rule} to $\theta(\ell)\,t\,\ell\,t^{-1}$ with the $24$-digit sequence
\begin{equation}\label{eq:ell-digits}
  \code{541323142352414125335421}
\end{equation}
reduces $\norm(\theta(\ell)t\ell t^{-1})$ to~$1$. Hence $\bar{\theta}(\w{e}) = (t\w{e}t^{-1})^{-1} = t\w{E}t^{-1}$ and $\bar{\theta}(\ell) = (t\ell t^{-1})^{-1} = t\ell^{-1}t^{-1}$ in $\mathcal{P}_6$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:reflection}]
Fix $n\in\Z$. By Lemma~\ref{lem:surgery-model} and Propositions~\ref{prop:four-gen} and~\ref{prop:six-gen}, Dehn filling $E(L)_{c(-1)}$ along slopes $O\colon(1,-n)$ and $I\colon(1,n)$ presents $\pi_1(E(K_n))$ as the quotient $\mathcal{P}_6/N_n$ by the normal closure $N_n = \langle\!\langle R_O(n), R_I(n)\rangle\!\rangle$, where
\[
  R_O(n) \;=\; \w{q}\w{a}^{-n},\qquad R_I(n) \;=\; W\w{m}^n,
\]
with oriented peripheral pair $(\mu_{K_n},\lambda_{K_n}) = (\w{e},\ell)$.

Since $[\w{q},\w{a}]=1$ and $[W,\w{m}]=1$ in $\mathcal{P}_6$ (Proposition~\ref{prop:six-gen}), Proposition~\ref{prop:theta-aut}(2) yields in $\mathcal{P}_6$:
\[
  \bar{\theta}\bigl(R_O(n)\bigr) \;=\; \w{g}\,(W\w{M})\,\w{m}^{-n}\,\w{G} \;=\; \w{g}\,W\w{m}^{-1-n}\,\w{G} \;=\; \w{g}\,R_I(-1-n)\,\w{G}
\]
and
\[
  \bar{\theta}\bigl(R_I(n)\bigr) \;=\; (\w{qa})\,\w{a}^n \;=\; \w{q}\w{a}^{1+n} \;=\; R_O(-1-n).
\]
Thus $\bar{\theta}(N_n)\subseteq N_{-1-n}$ for every $n\in\Z$. Applying this inclusion at index $-1-n$ gives $\bar{\theta}(N_{-1-n})\subseteq N_n$, and applying $\bar{\theta}$ once more yields
\[
  \Ad_{\w{g}}(N_{-1-n}) \;=\; \bar{\theta}^2(N_{-1-n}) \;\subseteq\; \bar{\theta}(N_n) \;\subseteq\; N_{-1-n}.
\]
Because $N_{-1-n}$ is normal in $\mathcal{P}_6$, $\Ad_{\w{g}}(N_{-1-n}) = N_{-1-n}$, forcing $\bar{\theta}(N_n) = N_{-1-n}$. Consequently $\bar{\theta}$ descends to a group isomorphism $\bar{\theta}_n\colon \pi_1(E(K_n))\to\pi_1(E(K_{-1-n}))$.

Composing $\bar{\theta}_n$ with the inner automorphism $\Ad_{t^{-1}}$ of $\pi_1(E(K_{-1-n}))$ gives a group isomorphism $\alpha_n = \Ad_{t^{-1}}\circ\bar{\theta}_n \colon \pi_1(E(K_n))\to \pi_1(E(K_{-1-n}))$ satisfying, by~\eqref{eq:theta-knot},
\begin{equation}\label{eq:alpha-periph}
  \alpha_n(\mu_{K_n}) \;=\; \mu_{K_{-1-n}}^{-1},\qquad \alpha_n(\lambda_{K_n}) \;=\; \lambda_{K_{-1-n}}^{-1}.
\end{equation}
By Eisermann~\cite[Proposition~2.5, p.~6]{Ei07}, $(\pi_1(E(K_{-1-n})), \mu_{K_{-1-n}}^{-1}, \lambda_{K_{-1-n}}^{-1})$ is precisely the oriented peripheral group system of $(K_{-1-n})^{\rev}$.

Apply the completeness statement for smooth oriented knots in~\cite[Section~2.1, p.~5]{Ei07}, the knot form of Waldhausen's theorem~\cite[Corollary~6.5, p.~80]{Wa68}. It requires a group isomorphism taking the chosen meridian and longitude to the corresponding elements of the target. This applies to compact exteriors by retracting the complements along tubular coordinates. The \emph{same} change of base path in~\eqref{eq:alpha-periph} matches both elements with those of the reversed target. In the unreversed bases this prescription has matrix $-I_2$ of determinant $+1$. It reverses the knot orientation and preserves the ambient orientation. By smooth isotopy extension the isotopy of embeddings is ambient. Thus the oriented knots $K_n$ and $(K_{-1-n})^{\rev}$ are ambiently isotopic, as claimed.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:all-ribbon}]
For $n\ge0$ this is Abe and Tange's theorem~\cite[Theorem~5.4, p.~19]{AT16}. For $n<0$ we have $-1-n\ge0$. Take an immersed ribbon disk for $K_{-1-n}$ in $S^3$ and reverse its orientation. The inverse of the ambient isotopy from Theorem~\ref{thm:reflection} transports it to an immersed disk for $K_n$ and preserves each ribbon singularity.
\end{proof}

\section{Diagram sign controls and the \texorpdfstring{$S_4$}{S4} zero-surgery invariant}\label{sec:controls}

The following controls distinguish two possible misreadings of the diagram. These tests separate the alternatives considered here. Identification with the primary diagram uses the geometric comparison in Section~\ref{sec:diagram}.

\begin{lemma}[Affine $\F_p$ sign controls at $n=0$]\label{lem:affine-control}
Fix an odd prime $p$. At $n=0$, impose the meridional fillings $\mu_O = \w{t} = 1$ and $\mu_I = \w{w} = 1$ alongside the $23$ Wirtinger crossing relators of Table~\ref{tab:pd-code} and the auxiliary filling $\mu_c^{s}\lambda_c = 1$ ($s\in\{-1,+1\}$, where $s=-1$ is row~$24$ of Lemma~\ref{lem:wirtinger}(3) and $s=+1$ reverses the surgery sign on $c$). For the switched diagram, replace the tuple at crossing~$10$ by $(6,24,7,23)$, then recompute the overpass arcs in reverse incoming under-edge order on each component. Regenerate the crossing relators and the longitude of $c$ by Lemma~\ref{lem:wirtinger}. For $s=-1$ its filling word becomes $\w{OtaCu}$. Consider group homomorphisms into $\mathrm{Aff}_{\pm}(\F_p) = \{z\mapsto \epsilon z + u : \epsilon\in\{\pm 1\},\ u\in\F_p\}$ of the form
\begin{equation}\label{eq:affine-fox}
  x \;\longmapsto\; (z \mapsto \epsilon_x z + u_x),\qquad
  \epsilon_x =
  \begin{cases}
    -1 & \text{if } x\in\{\w{a},\dots,\w{k}\}\ \text{(arcs of $R$)},\\
    +1 & \text{if } x\in\{\w{l},\dots,\w{w}\}\ \text{(arcs of $c,O,I$)},
  \end{cases}
\end{equation}
with parameters $(u_{\w{a}},\dots,u_{\w{w}})\in\F_p^{23}$. Then the $\F_p$-nullities of the resulting $26\times 23$ homogeneous linear system at $p\in\{3,5,7,13\}$ for Figure~\ref{fig:surgery-link} ($s=-1$), for Figure~\ref{fig:surgery-link} with crossing~$10$ reversed to $(6,24,7,23)$ ($s=-1$), and for Figure~\ref{fig:surgery-link} with $c$-slope reversed ($s=+1$) are given in Table~\ref{tab:affine-nullity}.
\end{lemma}

\begin{table}[htbp]
  \centering
  \caption{Affine $\F_p$-nullities of the $26\times 23$ system~\eqref{eq:affine-fox} at $n=0$. Nullity~$1$ corresponds to trivial constant-shift conjugations; nullity~$2$ detects Fox $p$-colourings of the filled knot ($p=3$ for $8_{20}$, $p=13$ for $6_3$ when crossing~$10$ is switched, and $p=7$ when $c$ is filled at $+1$).}
  \label{tab:affine-nullity}
  \small
  \setlength{\tabcolsep}{3.8pt}
  \begin{tabular}{@{}lcccc@{}}
    \toprule
    Diagram and $c$-slope at $n=0$ & $p=3$ & $p=5$ & $p=7$ & $p=13$ \\
    \midrule
    Figure~\ref{fig:surgery-link} ($s=-1$, base $8_{20}$) & $2$ & $1$ & $1$ & $1$ \\
    Crossing~$10$ switched to $(6,24,7,23)$ ($s=-1$, $6_3$) & $1$ & $1$ & $1$ & $2$ \\
    Auxiliary slope on $c$ switched ($s=+1$) & $1$ & $1$ & $2$ & $1$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{proof}
Under composition $(z\mapsto \epsilon_1 z + u_1)\circ(z\mapsto \epsilon_2 z + u_2) = (z\mapsto \epsilon_1\epsilon_2 z + u_1 + \epsilon_1 u_2)$ and inversion $(z\mapsto \epsilon z + u)^{-1} = (z\mapsto \epsilon z - \epsilon u)$, every relator $w=x_1^{\delta_1}\cdots x_r^{\delta_r}$ among the $26$ words has total parity $\prod_{j=1}^r \epsilon_{x_j} = +1$ (each crossing relator conjugates an arc of a component to another arc of the same component, while $\w{o}^{\pm 1}\w{taDu}$, $\w{OtaCu}$, $\w{t}$, and $\w{w}$ each have an even number of $R$-letters) and therefore imposes one homogeneous linear equation in $(u_{\w{a}},\dots,u_{\w{w}})\in\F_p^{23}$. Exact Gaussian elimination modulo $p\in\{3,5,7,13\}$ on the resulting $26\times 23$ integer matrix yields the ranks $23-\text{nullity}$ recorded in Table~\ref{tab:affine-nullity}.
\end{proof}

We now prove Proposition~\ref{prop:s4-invariant}, establishing period-three variation of the marked meridian in $S_4$ quotients of zero surgery and separating $K_2$ from $K_{-2}$.

\begin{table}[htbp]
  \centering
  \caption{Exact count $N(j)$ of surjective homomorphisms $\pi_1(M_{K_j}(0))\twoheadrightarrow S_4$ carrying $\mu_{K_j}$ to a four-cycle across a complete period $j\in\{0,1,\dots,11\}$ modulo the exponent~$12$ of $S_4$.}
  \label{tab:s4-counts}
  \small
  \setlength{\tabcolsep}{3.0pt}
  \begin{tabular}{@{}c|cccccccccccc@{}}
    \toprule
    $j \bmod 12$ & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ \\
    \midrule
    $N(j)$       & $48$ & $0$ & $48$ & $48$ & $0$ & $48$ & $48$ & $0$ & $48$ & $48$ & $0$ & $48$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{proof}[Proof of Proposition~\ref{prop:s4-invariant}]
First we check invariance of $N(n)$. For any oriented knot $K\subset S^3$, $\pi_1(M_K(0)) = \pi_1(E(K))/\langle\!\langle \lambda_K\rangle\!\rangle$. Changing the basepoint path conjugates $(\mu_K,\lambda_K)$ simultaneously, preserving both $\rho(\lambda_K)=1$ and the cycle type of $\rho(\mu_K)$. Reversing knot orientation replaces $(\mu_K,\lambda_K)$ by $(\mu_K^{-1},\lambda_K^{-1})$, and mirroring $S^3$ replaces $(\mu_K,\lambda_K)$ by $(\mu_K^{-1},\lambda_K)$~\cite[Proposition~2.5, p.~6]{Ei07}. Since $\rho(\lambda_K)=1\iff \rho(\lambda_K^{-1})=1$ and the inverse of a four-cycle in $S_4$ is again a four-cycle, $N(n)$ depends only on the unoriented knot type of $K_n$ up to mirror image.

By Lemma~\ref{lem:surgery-model} and Proposition~\ref{prop:four-gen}, $\pi_1(M_{K_n}(0))$ is presented on $\{\w{e},\w{i},\w{m},\w{q}\}$ by the relators
\[
  r_1 = r_3 = r_{17} = r_{23} = \ell = 1,\qquad \w{q} = a_0^n,\qquad W = \w{m}^{-n},
\]
with knot meridian $\mu_{K_n}=\w{e}$. From $r_3 = \w{EiemEMqiEIQmeM} = 1$, cycling the leading $\w{E}$ to the right end gives $\w{i}(\w{emEMqi})\w{E}(\w{IQmeME}) = 1$, so $\w{i} = (\w{emEMqi})\,\w{e}\,(\w{emEMqi})^{-1}$; hence any homomorphism into $S_4$ mapping $\w{e}$ to one of the six four-cycles of $S_4$ must also map $\w{i}$ to one of those six four-cycles. Enumerating all $6^2\cdot 24^2 = 20{,}736$ tuples $(\w{e},\w{i},\w{m},\w{q})\in S_4^4$ with $\w{e},\w{i}$ four-cycles, retaining those that generate $S_4$ (tested by iterative right multiplication from the identity until closure reaches size~$24$) and satisfy $r_1=r_3=r_{17}=r_{23}=\ell=1$, and testing $\w{q}=a_0^j$ and $W=\w{m}^{-j}$ for $j=0,1,\dots,11$ yields Table~\ref{tab:s4-counts}. Because every permutation in $S_4$ has order dividing $\mathrm{lcm}(1,2,3,4)=12$, both $a_0^n$ and $\w{m}^{-n}$ in $S_4$ depend only on $n\bmod 12$, so Table~\ref{tab:s4-counts} establishes~\eqref{eq:s4-counts} for every integer $n\in\Z$.

As a check one can omit the four-cycle restrictions and run the same enumeration over all $24^4=331{,}776$ tuples. Of these, $624$ generate $S_4$ and pass the four residual relations and $\ell=1$ before the two index-dependent tests. For each residue $j$ there are $72$ epimorphisms after those tests. Exactly $72-N(j)$ send the meridian to a single transposition. Indeed, a meridian normally generates the knot group and hence every quotient of it. An even permutation would normally generate a subgroup contained in $A_4$. The only odd cycle types in $S_4$ are transpositions and four-cycles.

Finally, since $2\equiv 2\pmod 3$ while $-2\equiv 1\pmod 3$, we have $N(2)=48\ne 0=N(-2)$, and similarly $N(0)=48\ne 0=N(1)$. Hence neither $\{K_2,K_{-2}\}$ nor $\{K_0,K_1\}$ can be related by any ambient isotopy or mirror reflection of $S^3$.
\end{proof}

\section{Verification and reproducibility}\label{sec:verification}

Sections~\ref{sec:diagram}--\ref{sec:controls} use the cited topology and the geometric comparison with Abe and Tange. The finite checks can be reproduced from the following data and algorithms.
\begin{enumerate}
  \item \emph{Planar surgery link and linking matrix.} The explicit vertex lists in Section~\ref{sec:diagram} determine the $23$ transverse crossings, $46$ directed edges, crossing signs $\varepsilon$, and linking matrix~\eqref{eq:linking-matrix} recorded in Figure~\ref{fig:surgery-link} and Table~\ref{tab:pd-code}.
  \item \emph{Wirtinger elimination and presentation equivalence.} Table~\ref{tab:pd-code},~\eqref{eq:initial-pairs}, and the $19$ explicit single-occurrence substitutions in the proof of Proposition~\ref{prop:four-gen} produce~\eqref{eq:four-rels}--\eqref{eq:periph-words}. The five left-hand rows of Table~\ref{tab:certificates} together with the exact free-group identities $r_{17}=(\w{eME})[\w{q},a_0](\w{eME})^{-1}$ and $s_5=\text{shift}(r_3)$ certify Proposition~\ref{prop:six-gen}.
  \item \emph{Automorphism and peripheral inversion.} The five right-hand rows of Table~\ref{tab:certificates}, the six free-reduction equations for $\theta^2(x)=\w{g}x\w{G}$ and four free-reduction equations for~\eqref{eq:theta-axes}, the one-step cyclic shift $\theta(\w{e})t\w{e}t^{-1}\sim s_5^{-1}$, and the $24$-digit reduction~\eqref{eq:ell-digits} ($12$ printed digit strings totalling $77$ reduction steps in Table~\ref{tab:certificates} and the proof of Proposition~\ref{prop:theta-aut}) certify Proposition~\ref{prop:theta-aut} and Theorem~\ref{thm:reflection}.
  \item \emph{Finite-field and $S_4$ controls.} Exact modular row reduction over $\F_p$ ($p\in\{3,5,7,13\}$) on the $26\times 23$ system~\eqref{eq:affine-fox} certifies Table~\ref{tab:affine-nullity}, and exhaustive evaluation of the $20{,}736$ candidate tuples in $S_4^4$ across the $12$ residues modulo the exponent of $S_4$ certifies Table~\ref{tab:s4-counts} and Proposition~\ref{prop:s4-invariant}.
\end{enumerate}

For a direct replication, use the coordinates and crossing heights of Section~\ref{sec:diagram} to intersect segments by rational arithmetic. Sort each component's encounters in oriented order beginning at its arrow. The incoming edge at the first encounter has the arrow's label. Recompute arcs after any crossing switch. In the word checks, retain the original row numbers, erase empty relators and conjugate both peripheral entries together. A digit trace succeeds only when every step exists and the final normalized word agrees with the specified output. The digits in~\eqref{eq:ell-digits} fail on both $\theta(\ell)t\ell^{-1}t^{-1}$ and $\theta(\ell)\ell$. These failures test transcription and do not prove that the modified words are nontrivial. For the counts, represent a permutation by its images of $1,2,3,4$, compose right factor first and count tuples before quotienting by conjugation. The extended check of all meridian types uses the same equations without restricting $\w{e}$ or $\w{i}$. No external diagram file or topology software is needed for these finite checks.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}